\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathbb D}
\newcommand{\bu}{\mathbf u}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title[Strict P\'olya on simply connected domains]{A short proof of the strict P\'olya inequality\\
on simply connected planar domains}
\date{December 9, 2026}

\begin{document}
\begin{abstract}
We give a short proof of Tang and Wang's strict Dirichlet P\'olya
inequality for simply connected planar domains. Their boundary
transport turns the area of the domain into a bound on the total
rotation of the holonomy. We use Green's identity on a shrinking collar
to show that each Dirichlet mode forces a full turn. Tang and Wang's partial trace estimate
makes the inequality strict. This post serves as an accompanying
document to an upcoming article by its contributor.
\end{abstract}
\maketitle

Let $\lambda_1(\Omega)\leq\lambda_2(\Omega)\leq\cdots$ be the Dirichlet
eigenvalues of a nonempty bounded planar domain, repeated with
multiplicity. We take the Laplacian of the Dirichlet form on
$H^1_0(\Omega)$, which requires no boundary regularity. Weyl's law
gives $\lambda_k(\Omega)\sim4\pi k/|\Omega|$~\cite{Weyl,BS}.
In 1954 P\'olya asked whether $4\pi k/|\Omega|$ is a strict lower
bound at every rank for a region bounded by a closed curve~\cite{Polya}.
Tang and Wang proved the inequality for every bounded simply connected
planar domain.

\begin{theorem}[Tang--Wang, {\cite[Theorem~1.2]{TW}}]\label{thm:tw}
Every nonempty bounded simply connected domain $\Omega\subset\mathbb R^2$
satisfies $|\Omega|\lambda_k(\Omega)>4\pi k$ for all $k\geq1$.
\end{theorem}

Tang and Wang construct a boundary transport from the Helmholtz equation
and recover its total angular speed from the area form~\cite[\S\S2--3]{TW}.
To relate its eigenphases to the Dirichlet spectrum, they use the
Dirichlet-to-Neumann map and a Cayley transform~\cite[\S\S4--5]{TW}.
Here we read the direction of each crossing from the energy of a
Dirichlet eigenfunction restricted to a slightly smaller domain. We
obtained this argument independently of Baur, who gives it in his
proof of an exact counting formula for rectifiable Jordan
domains~\cite[\S4]{BaurJordan}. For strictness we use Tang and Wang's
count of the turns by a partial trace~\cite[\S6]{TW}.

Identify the
plane with $\mathbb C$, let $Se_m=e_{m+1}$ be the unilateral shift on
$\ell^2=\ell^2(\{1,2,\ldots\})$, and let $P_1=[S^*,S]$ be the projection
onto $e_1$. The operator-valued $1$-form
\[
                   A=\tfrac i2\,(S^*\,dz+S\,d\overline z)
\]
is skew-adjoint, so it defines unitary parallel transport. Its curvature
is a multiple of $P_1$: transport around a small positively oriented
square of area $\varepsilon$ is $I-\tfrac{i}{2}\varepsilon P_1+o(\varepsilon)$.
Along the boundaries of a conformal exhaustion of $\Omega$, the
eigenvalues of the holonomy therefore turn clockwise, with total angular
speed half the rate at which area is swept out. Each Dirichlet mode at
energy one forces an eigenvalue through a full turn, and after rescaling
to energy $\lambda_k(\Omega)$ this gives $2\pi k<\lambda_k(\Omega)|\Omega|/2$.
On the disc, Levitin, Polterovich and Sher proved the inequality by
counting lattice points~\cite{LPS}. With Filonov they extended the
Dirichlet result to Euclidean balls~\cite{FLPS}. The shift $S$ also
appears in the tridiagonal operator whose eigenvalues are the zeros of
$\nu\mapsto J_\nu(x)$ at fixed $x>0$~\cite[\S3]{Ikebe}.
This operator underlies the independent proofs of the disc inequality in Baur's
paper~\cite[Remark~4.5]{BaurDisc} and in the companion paper~\cite{Disc}.

\section{Holonomy along an exhaustion}

For $a\in L^2(S^1)$, with $d\sigma$ the normalized arclength, put
\[
 u_m(z)=\int_{S^1}\overline\omega^{\,m}a(\omega)\,
                e^{i\re(z\overline\omega)}\,d\sigma(\omega)
 \qquad(m\in\mathbb Z).
\]
Since $\re(z\overline\omega)=\frac12(z\overline\omega+\overline z\omega)$,
differentiation under the integral gives
$\partial_zu_m=\frac i2u_{m+1}$ and $\partial_{\overline z}u_m=\frac i2u_{m-1}$.
In particular $u=u_0$ solves $\Delta u=4\partial_z\partial_{\overline z}u=-u$;
it is a \emph{Herglotz wave}. By Parseval its jet
$\bu=(u_1,u_2,\ldots)$ is a smooth $\ell^2$-valued function, and along
any $C^1$ curve $\gamma$
\begin{equation}\label{eq:jet}
 \tfrac d{dt}(\bu\circ\gamma)
 =A(\dot\gamma)(\bu\circ\gamma)+\tfrac i2\,\overline{\dot\gamma}\,h\,e_1,
 \qquad h=u\circ\gamma,
\end{equation}
where $A(X)=\frac i2(XS^*+\overline XS)$ is the form evaluated on
$X\in\mathbb C$. The full sequence $(u_m)_{m\in\mathbb Z}$, the Fourier
coefficients of $a(\omega)e^{i\re(z\overline\omega)}$, obeys the same
equation with the bilateral shift, a flat connection. Truncating to
$m\geq1$ creates the source term, through which $h$ enters, and the
curvature
\begin{equation}\label{eq:curv}
                  [A(X),A(Y)]=\tfrac i2\im(\overline XY)\,P_1 .
\end{equation}

Fix a conformal map $F:\D\to\Omega$, and write $\Omega_r=F(r\D)$ and
$\gamma_r(t)=F(re^{it})$ for $0\leq r<1$. Let $\Psi_r(t)$ be the
transport from $F(0)$ out along the radius $F([0,r])$ and then along
$\gamma_r$ to $\gamma_r(t)$. Thus $\Psi_0=I$,
$\partial_r\Psi_r(0)=A(F'(r))\Psi_r(0)$ and
$\partial_t\Psi_r(t)=A(\partial_t\gamma_r)\Psi_r(t)$. The holonomy $V_r=\Psi_r(0)^*\Psi_r(2\pi)$ of the loop that runs out along
the radius, once around $\partial\Omega_r$ and back, starts at $V_0=I$.
Its rate of change integrates the curvature:
\begin{equation}\label{eq:speed}
 G_r:=iV_r^*\partial_rV_r
 =\frac r2\int_0^{2\pi}|F'(re^{it})|^2\,\Psi_r(t)^*P_1\Psi_r(t)\,dt,
 \qquad\Tr G_r=\frac12\frac d{dr}|\Omega_r| .
\end{equation}
Indeed, $W=\Psi_r^*(\partial_r\Psi_r-A(\partial_r\gamma_r)\Psi_r)$ vanishes
at $t=0$ and, by the radial equation, equals $V_r^*\partial_rV_r$ at
$t=2\pi$. The mixed derivatives of $\gamma_r$ cancel in its
$t$-derivative, which is
$\Psi_r^*[A(\partial_t\gamma_r),A(\partial_r\gamma_r)]\Psi_r$.
Now~\eqref{eq:curv}, with $\partial_t\gamma_r=ir\,\partial_r\gamma_r$ and
$|\partial_r\gamma_r|=|F'(re^{it})|$, gives the integrand. For the trace,
each $\Psi_r^*P_1\Psi_r$ is a rank-one projection and
$r|F'(re^{it})|^2\,dr\,dt$ is the area element.

The operator $G_r$ is positive, trace class, and injective for $r>0$: if
$\langle G_rw,w\rangle=0$ then $y=\Psi_r(\cdot)w$ has $y_1\equiv0$. Since $\partial_t\gamma_r$ never vanishes, the components
of $\dot y=A(\partial_t\gamma_r)y$ give in turn $y_2\equiv0$,
$y_3\equiv0$, and so on. As $\partial_rV_r=-iV_rG_r$, the operator
$V_r-I$ is trace class, so each eigenvalue $e^{-i\theta}$ with
$0<\theta<2\pi$ is isolated and of finite multiplicity. The holonomy is
real analytic in $r$. A Riesz projection and a local logarithm reduce its
eigenvalues near $e^{-i\theta}$ to those of an analytic Hermitian matrix
family, which have analytic branches with orthonormal
eigenvectors~\cite{Rellich}. Along a branch with unit eigenvector $w$,
\begin{equation}\label{eq:angular}
                    \theta'(r)=\langle G_rw,w\rangle>0 ,
\end{equation}
so the eigenvalues turn clockwise. Followed backwards, a branch can
disappear only at the spectral point $1$ with angle tending to $0$, since its angle
decreases, eigenvalues at interior angles are isolated, and $V_0=I$. A
branch that runs from angle $0$ to angle $2\pi$ is a \emph{full turn}.
It \emph{ends} at $\rho$ if its angle tends to $2\pi$ as $r\uparrow\rho$.

\section{Dirichlet modes force full turns}

\begin{proposition}\label{prop:turns}
If $1$ is a Dirichlet eigenvalue of $\Omega_\rho$ with multiplicity $m$,
then at least $m$ full turns end at $\rho$.
\end{proposition}

Tang and Wang's resonance estimate~\cite[Proposition~5.3]{TW} locates
the phases just before a turn ends. For the corresponding energy
identity and arc estimate in Baur's paper, see
\cite[Lemma~4.2 and Proposition~4.1]{BaurJordan}. For a Herglotz wave
$u$ and $0<r<1$, put
$h=u\circ\gamma_r$, $v=\Psi_r(0)^*\bu(\gamma_r(0))$ and
$a_r(u)=\int_{\Omega_r}(|\nabla u|^2-|u|^2)\,dx$. Then
\begin{equation}\label{eq:green}
 \langle(V_r-I)v,v\rangle=\frac{a_r(u)}{2i}
                  +O\bigl(\|h\|_{H^1(S^1)}^2\bigr),
\end{equation}
uniformly for $r$ in compact subsets of $(0,1)$. To see this, note that
$y(t)=\Psi_r(t)v$ starts at $\bu(\gamma_r(0))$ and solves~\eqref{eq:jet}
without the source term. With inner products
linear in the first argument, skew-adjointness leaves
$\frac d{dt}\langle y,\bu\circ\gamma_r\rangle
=-\frac i2\dot\gamma_r\,y_1\overline h$, so
\[
   2i\langle(V_r-I)v,v\rangle=\int_0^{2\pi}\dot\gamma_r\,y_1\overline h\,dt .
\]
By variation of constants,
$\|y-\bu\circ\gamma_r\|_\infty\leq\frac12\|\dot\gamma_r\|_2\|h\|_2$, so
replacing $y_1$ by $u_1\circ\gamma_r$ costs $O(\|h\|_2^2)$. Finally, let
$\tau=\dot\gamma_r/|\dot\gamma_r|$ and let $\nu=-i\tau$ be the outward
normal. Since $2\tau\partial_z=\partial_\tau+i\partial_\nu$ and
$u_1=-2i\partial_zu$, we get
$\dot\gamma_r\,(u_1\circ\gamma_r)
=|\dot\gamma_r|\,(\partial_\nu u)\circ\gamma_r-i\,\partial_th$.
By Green's identity the normal term contributes
$\int_{\partial\Omega_r}\overline u\,\partial_\nu u\,ds=a_r(u)$, and the
tangential term at most $\|\partial_th\|_2\|h\|_2$.

Now let $\mathcal E$ be the eigenspace and $\varphi\in\mathcal E$. Since
$a_\rho(\varphi)=0$, the number $-a_r(\varphi)$ is the integral of
$|\nabla\varphi|^2-|\varphi|^2$ over the collar
$\Omega_\rho\setminus\Omega_r$. The eigenfunction is smooth up to the
analytic curve $\partial\Omega_\rho$ and vanishes there. Hence
$\varphi\circ\gamma_r=O(\rho-r)$ in $C^1$, and
\[
 \frac{-a_r(\varphi)}{\rho-r}\longrightarrow
 \rho\int_0^{2\pi}|(\partial_\nu\varphi)(\gamma_\rho(t))|^2\,
                  |F'(\rho e^{it})|^2\,dt
 \qquad(r\uparrow\rho).
\]
The limit is positive for $\varphi\neq0$, since zero Cauchy data would
make the zero extension of $\varphi$ a compactly supported solution of
$\Delta\varphi+\varphi=0$ in the plane, which vanishes by Fourier transform. Since $\mathcal E$ is finite dimensional, there is $c>0$ such
that for $r<\rho$ close to $\rho$ and all $\varphi\in\mathcal E$,
\begin{equation}\label{eq:orders}
 -a_r(\varphi)\geq c(\rho-r)\|\varphi\|^2,\qquad
 \|\varphi\circ\gamma_r\|_{H^1(S^1)}^2=O\bigl((\rho-r)^2\bigr)\|\varphi\|^2 .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:turns}]
For $0<\alpha<\pi/2$, the chord from $1$ to $e^{2i\alpha}$ cuts off the arc
$0<\arg z<2\alpha$ of the unit circle, on which
$\re(e^{-i\alpha}(z-1))>0$. Let $C$ be the constant in~\eqref{eq:green}
near $\rho$. By~\eqref{eq:orders}, for $r$ close to $\rho$ and nonzero
$\varphi\in\mathcal E$,
\[
 \re\bigl(e^{-i\alpha}a_r(\varphi)/2i\bigr)
 =-\tfrac12a_r(\varphi)\sin\alpha
 >C\|\varphi\circ\gamma_r\|_{H^1(S^1)}^2 .
\]
Both sides are continuous in $C^1(\overline{\Omega_r})$. Choose
$r<r'<\rho$. The analytic Jordan domain $\Omega_{r'}$ has connected
exterior, so the Herglotz density theorem of Colton and
Sleeman~\cite[Theorem~2.3]{CS} approximates each element of a basis of
$\mathcal E$ in $H^1(\Omega_{r'})$ by Herglotz waves. Interior elliptic
estimates give convergence in $C^1(\overline{\Omega_r})$, and the strict
inequality persists on the span of close approximations.
By~\eqref{eq:green}, the corresponding vectors
$v$ span an $m$-dimensional space on which
$\re(e^{-i\alpha}\langle(V_r-I)v,v\rangle)>0$. By the spectral theorem,
$V_r$ has at least $m$ eigenvalues on the arc $0<\arg z<2\alpha$, that is,
with $2\pi-2\alpha<\theta<2\pi$.

Each of them lies on a branch that has crossed $\theta=\pi$ at a radius
in $[0,\rho]$. By compactness only finitely many branches do so, since
near each radius the eigenvalues near $-1$ form finitely many branches of
positive speed. Each of these either ends before $\rho$ or has an
increasing angle with a limit at $\rho$. As $\alpha$ is arbitrary, at
least $m$ of the limits equal $2\pi$.
\end{proof}

\section{Counting the turns}

Fix $k$, let $\lambda=\lambda_k(\Omega)$, and let $E>\lambda$. For
$\ell\leq k$, the function $r\mapsto\lambda_\ell(\Omega_r)$ is
nonincreasing because the domains increase. It tends to infinity as
$r\to0$, since $\Omega_r$ lies in a disc of radius $O(r)$, and to
$\lambda_\ell(\Omega)<E$ as $r\to1$, since compactly supported functions
are dense in $H^1_0(\Omega)$. It is continuous on $(0,1)$: pulled back to
$\D$, the Dirichlet energy is unchanged and the mass acquires the weight
$r^2|F'(rz)|^2$, which is bounded below and continuous in $r$ uniformly
on $\D$. Choose $\rho_\ell$ with
$\lambda_\ell(\Omega_{\rho_\ell})=E$. At a radius chosen $j$ times, $E$ is
an eigenvalue of multiplicity at least $j$. Dilation by $\sqrt E$ moves
it to energy one, so Proposition~\ref{prop:turns}, applied to
$\sqrt E\,F$, gives $j$ full turns ending at that radius. In all we
obtain $k$ distinct full turns.

Let $G_{E,r}$ be the operator~\eqref{eq:speed} for $\sqrt E\,F$. For a
positive compact operator $G$, let $S_k(G)$ be the sum of its $k$ largest
eigenvalues. By Ky Fan's maximum principle~\cite[Theorem~1]{Fan}, this
is the maximum of $\Tr(QG)$ over rank-$k$ orthogonal projections $Q$.
At each radius, the eigenvectors of the turns in
progress form an orthonormal family of size at most $k$.
By~\eqref{eq:angular}, their speeds therefore add up to at most
$S_k(G_{E,r})$. Integrating over the turns,
\[
                  2\pi k\leq\int_0^1S_k(G_{E,r})\,dr .
\]
Let $E\downarrow\lambda$. The transport depends continuously on the scale
$\sqrt E$, so $G_{E,r}\to G_{\lambda,r}$ in norm for every $r$, and
$|S_k(G)-S_k(G')|\leq k\|G-G'\|$. Dominated convergence applies because
$S_k(G_{E,r})\leq\Tr G_{E,r}=\frac E2\frac d{dr}|\Omega_r|$, which for
$E<\lambda+1$ is at most $\frac{\lambda+1}2\frac d{dr}|\Omega_r|$. Finally,
$G_{\lambda,r}$ is injective, so it has infinitely many positive
eigenvalues and $S_k(G_{\lambda,r})<\Tr G_{\lambda,r}$. Therefore
\[
 2\pi k\leq\int_0^1S_k(G_{\lambda,r})\,dr
       <\int_0^1\Tr G_{\lambda,r}\,dr=\frac{\lambda_k(\Omega)|\Omega|}2 .
\]

\end{document}